\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,xcolor,hyperref}
\definecolor{ink}{RGB}{22,65,102}
\hypersetup{pdftitle={Who Would Sell the St. Petersburg Ticket?},pdfauthor={C. M. Hong},
colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\title{Who Would Sell the St.~Petersburg Ticket?}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\ifdefined\pdfgentounicode
\input glyphtounicode
\fi
\begin{document}
\begin{abstract}
The St.~Petersburg game has an infinite expected prize, yet few people would pay \$20 to play. Who would sell the ticket at that price? No finite fortune can guarantee the prize, even on a tiny fraction of a ticket. If the seller caps the prize and backs it with cash, raising the expected payment by one dollar requires quadrupling the cap. When buyer and seller disagree about the odds, the seller may tie up nearly everything to sell almost nothing.
\end{abstract}
\maketitle

\section*{An offer}
A stranger offers you a game. She will toss a fair coin until it lands heads. If heads comes on the first toss you receive one dollar. If it comes on the second you receive two, on the third four, and the prize keeps doubling until the first head appears. A ticket costs \$20. Do you buy?

Most people decline, and with reason. The prize exceeds \$20 only if the first five tosses are all tails, which happens once in thirty-two games. Yet the average prize is infinite. A first head on toss $n$ has probability $2^{-n}$ and pays $2^{n-1}$ dollars, so every toss contributes half a dollar:
\[
 \tfrac12\cdot1+\tfrac14\cdot2+\tfrac18\cdot4+\cdots=\tfrac12+\tfrac12+\tfrac12+\cdots=\infty .
\]
Someone who cared only about the average would pay any price you named. This is the familiar question of the St.~Petersburg paradox. Why does the buyer hesitate?

Now look at the stranger. She has promised to pay whatever the coin decides. After thirty tails she owes more than a billion dollars. After fifty she owes more than a quadrillion. Who is she, and where does she keep the money?

\section*{Three centuries of advice to the buyer}
The problem began in letters. In 1713 Nicolaus Bernoulli put a version with a die to Pierre R\'emond de Montmort. In 1728 the young Genevan mathematician Gabriel Cramer replaced the die by a coin and remarked that no sensible person would give twenty for the game \cite{Letters}. His unit was simply a coin. I use dollars throughout. Two influential replies concern the buyer.

The first tells the buyer to \emph{ignore very small chances}. Nicolaus Bernoulli suggested dropping every outcome with probability $1/32$ or less. Four terms survive and the game is worth two dollars. Buffon stopped at the tenth toss, whose probability is $1/1024$, and arrived at five. He also had a child play the game 2,048 times. The prizes came to 10,057 \'ecus, a little under five per game \cite{Buffon}.

The second tells the buyer to \emph{value large prizes less}. A dollar means more to a beggar than to a banker. Cramer tried square roots. In his 1738 memoir for the St.~Petersburg Academy, Daniel Bernoulli proposed logarithmic utility \cite{Bernoulli}. The marginal value of a dollar is inversely proportional to wealth. Double your wealth and that marginal value halves. Table~1 shows the most such a buyer would pay.

\begin{center}
\small\textsc{Table 1.} The highest price a buyer with logarithmic utility would accept\par\smallskip
\begin{tabular}{@{}rr@{}}\toprule
Buyer's wealth & Highest acceptable price\\\midrule
\$20 & \$3.31\\
\$100 & \$4.36\\
\$1,000 & \$5.97\\
\$1,000,000 & \$10.94\\
\$1,000,000,000 & \$15.92\\\bottomrule
\end{tabular}
\end{center}

A billionaire of Daniel Bernoulli's kind would turn down the stranger's offer. Even with a billion dollars in the bank, the most this buyer would pay is \$15.92.

Both approaches assume that the winner gets paid. As early as the eighteenth century, Alexis Fontaine asked how much money the two players could put on the table \cite{Fontaine}. Let us ask the stranger.

\section*{The seller's problem}
Suppose the stranger owns a million dollars and sells you one ticket for \$20. She now has \$1,000,020. If the first twenty tosses are tails, she owes at least \$1,048,576 and cannot pay. The chance is slightly less than one in a million, which many sellers would accept. It is still a chance, and she promised to pay every time.

Could she reduce the risk by selling less? Let her sell a thousandth of a ticket for two cents. She is ruined after thirty tails instead of twenty. The risk has fallen by a factor of 1,024. It is still there. The argument is general. A seller with wealth $W$ who sells a quantity $t$ at price $p$ holds
\[
 W+tp-tX
\]
once the prize $X$ is known. However large $W$ is, and however small $t$ is, some run of tails makes this negative. A seller who must be able to pay in every case can sell nothing at all.

If the stranger keeps her promise, even the smallest prize returns \$1. On a \$20 ticket the most you can lose is \$19. Her potential loss has no limit. The paradox usually asks why anyone would refuse such a good bet. From across the table the question is why anyone would offer it.

Modern finance adds a curious footnote. Suppose cash and the ticket are the only things that can be traded, and suppose for a moment that every promise is kept. A price is then ruled out only if it lets some trader make money without risk. At \$20, a buyer loses if heads comes early and a seller loses if it comes late, so neither has a sure profit. The same is true at every price above one dollar. The market's most basic test accepts twenty, or two, or two million. It tells us which prices are consistent. It cannot tell us whether the seller is good for the money.

\section*{Thirteen dollars}
Cramer arrived at a cap by asking how much a huge prize was worth to him. In his 1728 letter he treated all sums above $2^{24}$ dollars as worth just that amount \cite{Letters}. The first twenty-four tosses contribute half a dollar each. All later tosses together have probability $2^{-24}$ and pay $2^{24}$, which adds one more:
\[
 \frac{24}{2}+2^{24}\cdot 2^{-24}=13 .
\]
Infinity has become thirteen. For Fontaine the cap had a different meaning. The banker could pay out only what was on the table, including both his own stake and the buyer's payment \cite{Fontaine}.

A cap turns an impossible promise into a possible one, and it lets us ask what the promise costs to keep. To guarantee Cramer's version, the seller must be able to produce \$16,777,216. The buyer's payment barely helps. If all thirteen dollars go into the pot, the seller must still find \$16,777,203. Table~2 shows how the burden grows.

\begin{center}
\small\textsc{Table 2.} What it takes to back one capped ticket\par\smallskip
\begin{tabular}{@{}rrrr@{}}\toprule
Cap on the prize & Average prize & Chance the cap falls short & Cash held per dollar of average prize\\\midrule
\$16 & \$3 & 1 in 32 & \$5\\
\$1,024 & \$6 & 1 in 2,048 & \$171\\
\$1,048,576 & \$11 & 1 in 2,097,152 & \$95,325\\
\$16,777,216 & \$13 & 1 in 33,554,432 & \$1,290,555\\\bottomrule
\end{tabular}
\end{center}

With a fair coin, doubling the cap adds fifty cents to the average prize. \emph{To raise the average by one dollar, the seller must quadruple the cap.} Take the last two rows of Table~2. Raising the average from \$11 to \$13 requires sixteen times as much cash to back one ticket.

\section*{A small market}
A cap also allows a proper market, with a buyer, a seller and a price they both accept. Let the seller set aside enough cash to cover the cap on every ticket she sells. If the prize exceeds the cap, the buyer receives the cap and bears the rest.

Suppose both parties dislike risk, have fixed fortunes and agree about the odds. Above the average prize the buyer walks away. Below it the seller does. At the average itself neither wants to take the risk. For trade to occur here, the buyer's estimate of the average payment must exceed the seller's.

Now raise the cap. Two things happen at once. Each ticket becomes a better promise, because it covers more outcomes. Each ticket also locks up more of the seller's cash, so she can sell fewer of them. Does she end up tying down less of her wealth, or more?

Here is an example. Buyer and seller each own \$100 and have logarithmic utility. The buyer thinks the first toss will be tails with probability $3/4$, the seller with probability $1/4$. After the first toss they agree that the coin is fair. The seller must fund the cap from her own money. For each cap there is exactly one price at which the buyer wants to buy precisely what the seller wants to sell.

\begin{center}
\small\textsc{Table 3.} One buyer, one seller and a rising cap\par\smallskip
\begin{tabular}{@{}rrrr@{}}\toprule
Cap on the prize & Price & Tickets sold & Share of seller's wealth set aside\\\midrule
\$4 & \$2.16 & 25 & 100\%\\
\$16 & \$3.28 & 5.66 & 90\%\\
\$128 & \$5.22 & 0.67 & 85\%\\
\$1,024 & \$7.32 & 0.086 & 88\%\\
\$1,048,576 & \$14.72 & 0.000090 & 94\%\\
\$1.1 trillion & \$29.70 & $8.9\times10^{-11}$ & 97\%\\\bottomrule
\end{tabular}
\end{center}

The third column collapses. By the last row the seller is parting with less than a billionth of a ticket. The fourth column falls at first, then turns and climbs. At very high caps she has set aside nearly everything she owns in order to sell almost nothing.

Why does the last column approach 100\%? The companion paper shows that this happens exactly when the gap between the two estimates grows without bound, under conditions given in the Notes.

Imagine the seller has pledged nearly everything. A long run of tails could leave her almost destitute. Each time the cap doubles, the chance of a shortfall under the fair coin halves, but the amount at stake per ticket doubles. To accept that exposure she needs a price increasingly far above her own estimate of the average payment. The price stays within a fixed distance of the buyer's estimate, so the two estimates must pull apart. In Table~3 their gap widens by fifty cents with every doubling of the cap.

\section*{How many prices?}
Why just one price in each row? Suppose neither person becomes more reluctant to take a bet of fixed size as wealth rises. Then the price is unique at every cap with strict gains from trade \cite[Proposition~5.2]{Companion}. The argument extends one that He and Treich gave for prediction markets \cite{HT}.

Now change the players. In a second example \cite[Theorem~8.1]{Companion}, the buyer becomes much more cautious over a particular range of wealth. With a \$2 cap funded in advance, three prices clear the market, about \$1.05, \$1.38 and \$1.65. At each price the same buyer wants exactly the one ticket the seller can finance. A higher price leaves the buyer poorer even after a win. In this range, lower wealth makes him willing to take more risk, enough to offset the higher price.

The three prices belong to a modest wager with prizes of one or two dollars. The infinite tail plays no part in them. Its effect appears at very large caps, where it claims nearly the whole of the seller's purse.

\section*{When nobody has to pay}
One kind of St.~Petersburg prize needs no seller. Imagine that the coin decides how productive a new invention will be. The prize is then fresh output, and nobody has to hand it over. The difficulty of delivery disappears, and another consideration takes its place. In the worlds where the invention pays a billion, everyone is rich and one more dollar matters little. For many ordinary preferences, including Daniel Bernoulli's logarithm, this is enough to give the prize a finite value.

The same table of prizes can therefore describe two different things. As new wealth, its value is limited by abundance. As a wager, it is limited by the purse of the person who sold it.

\section*{Back to the stranger}
So who would sell the ticket for \$20? Three kinds of people might.

The first has not done the sum. The second has, and accepts a roughly one-in-a-million chance of going bankrupt and leaving the winner unpaid. The third writes a cap into the contract, shows you the cash, and sells you a different ticket. The first two are offering a promise they cannot keep. Only the third is offering something whose price is worth discussing.

Any promise with a small chance of an enormous payment raises the same question, whether it is called a lottery ticket, an insurance policy or a guarantee. The usual advice is to ask how likely the event is and how much it pays. The St.~Petersburg ticket suggests a third question, and it is a good one to ask first. \emph{If I win, who pays me?}

\newpage
\section*{Notes}
This essay accompanies \emph{The St.~Petersburg Paradox, Collateral, and the Limits of Rational Valuation Under Extreme Uncertainty} \cite{Companion}. Sections~5 and~6 give the assumptions and proofs for the results on trade, uniqueness and collateral. Sections~8 and~9 establish the three prices in the second example.

For the general result in Theorem~6.1, each party has fixed positive initial wealth and a twice continuously differentiable, strictly increasing and strictly concave utility function whose marginal utility tends to infinity as wealth falls to zero. The buyer's expected payment exceeds the seller's at each cap. Each party assigns every outcome a probability between fixed positive multiples of its fair-coin probability.

\emph{Tables 1 and 2.} Both use a fair coin throughout. Table~1 gives the most a buyer with logarithmic utility would pay for one uncapped ticket, assuming full payment. Table~2 uses the stated caps. A shortfall occurs only when the original prize strictly exceeds the cap. The final column divides the cap by the average payment and rounds to the nearest dollar.

\emph{Table 3.} Both parties start with \$100 and have logarithmic utility. The buyer puts the chance of tails on the first toss at $3/4$, the seller at $1/4$. Both regard all later tosses as fair. The seller cannot pledge the sale proceeds. The six caps in dollars are $2^k$ for $k=2,4,7,10,20,40$. Each column is rounded separately.

The program \texttt{Essay\_Checks.py} reproduces all three tables using only Python's standard library.

\end{document}